\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdfauthor={Kunal Tyagi},pdftitle={Competing with causal attention in one pass},
pdfsubject={Sequential learning from a single word}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\nm}[1]{\lVert #1\rVert}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\T}{\mathsf T}

\newcommand{\ud}{\mathrm{d}}

\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Competing with causal attention in one pass\par}
\vspace{.6em}
{\large A sequential predictor from two orders of its own errors\par}
\vspace{.55em}
{\small Kunal Tyagi\quad\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}\quad 1 January 2027}
\end{center}
\begin{abstract}
Can we compete with the best causal attention network on a word without storing the word or evaluating any of the networks? We construct a streaming predictor for a class with fixed finite alphabets, bounded weights and total residual step, and arbitrarily large finite width and depth. On a single word its worst-case excess log loss is $O(\log^3 n)$, matching a previous information bound. Each prediction uses $O(\log^2 n)$ real operations and registers for fixed class parameters. A rational implementation uses polynomially many bits and bit operations in $\log n$ per symbol. The learner fits short polynomial trends and corrects them with ordered products of its own errors. For every comparator, a finite-state Poisson equation converts deviations from an unknown analytic curve into precisely the quantities for which these corrections earn likelihood. A second formulation uses just two online logistic regressions. It extends the rate to inputs with small prefix discrepancies, including a high-probability bound uniform over all label sequences for exogenous finite-state Markov inputs with a single closed class. A ternary construction with exactly balanced transition counts separates bounded smooth transition curves from one uniform attention head by $\Omega(\sqrt n)$ nats on a block. Experiments illustrate this separation and the limitations of the corrections at finite lengths.
\end{abstract}

\section{Learning without reconstructing the comparator}
Suppose a reader assigns the next symbol a probability after looking at the entire prefix. Fix a family of readers. One possible learning rule sums the largest likelihood of each possible future string, then divides the sums for nested prefixes. This construction can establish a sharp theorem even when computing a single prediction is out of reach.

For a bounded class of causal attention readers the information problem was addressed in a companion paper \cite{word}. Here we ask for a learner that sees each symbol once and can discard it. The problem is subtle even given the structure in that paper. On a short block every model has a smooth reference curve. Under a suitable law, deviations from these curves are typically small. A learner is scored on \emph{every} string and the hindsight model can exploit just those deviations that are atypical. Fitting the curves alone leaves an unpaid term.

Our solution uses the learner's own mistakes twice. First we retain a quadratic credit for approximating an unknown reference curve poorly when the learner has lower loss. Second, we construct normalized probability corrections whose likelihood increases whenever cumulative errors or ordered error products are large. A pathwise inequality relates the unpaid term to the sum of these credits. The learner never computes the reference trajectory, identifies the network or searches a net of forecast functions.

The same argument leads to a broader result in Section~\ref{sec:flow}. A pair of online logistic regressions competes with these readers whenever a flow of transitions explains the input counts at all prefixes of short blocks. This condition can hold on a single word, on an externally imposed sequence and on a random controlled process. The explaining transition law may be chosen in hindsight. The algorithm never fits it.

\section{Protocol and guarantees}\label{sec:model}
At row $j$ a learner sees $s_j\in\mathcal S$, with $|\mathcal S|=d$, forecasts a probability vector on $[m]$, then observes $y_j\in[m]$. Let $m\ge2$. A designated feedback rule is a map $F:\mathcal S\times[m]\to\mathcal S$. In the ordinary word problem $s_j=x_j$, $y_j=x_{j+1}$ and $F(s,y)=y$. Other examples store the last $r$ symbols or append a phase modulo a fixed period. We allow arbitrary departures $s_{j+1}\ne F(s_j,y_j)$. These are observed on arrival of the next input. The product of assigned probabilities along a realized path is denoted by $L_n$. We use natural logarithms.

\smallhead{Readers.}
A comparator starts with $z_j^0=e_{s_j}$, a learned lookup, and uses a succession of layers of the form
\begin{align}
 H_j&=\frac{\sum_{v\le j}\exp(z_j^\T Q z_v)D z_v}
 {\sum_{v\le j}\exp(z_j^\T Q z_v)},\label{eq:head}\\
 z_j^+&=z_j+h\tanh(Bz_j+C H_j+b_0).\label{eq:layer}
\end{align}
The prediction is $\operatorname{softmax}(U z_j^{\rm final})$. Parameters can differ by layer. Each reader has finite width and depth with no common upper bound. We require $h\ge0$, $\sum h\le T$, lookup and bias entries of magnitude at most $M_0$, $\sum_{a,b}|Q_{ab}|\le M_0$ and maximum absolute row sum at most $M_0$ for the remaining linear maps. Take $T>0$ and $M_0\ge1$. Denote the class by $\mathcal F$. There are no positional features beyond the supplied state, normalization layers or other attention masks. The hidden norm is the sup norm. The absolute bounds, including the total bound on $Q$, matter for width independence.

\smallhead{Blocks.}
After a constant initial segment, begin a block when $P$ rows have been processed. Its planned length is $B_P=\lfloor\delta P\rfloor$ for a sufficiently small fixed $\delta>0$. Begin the next block with $P$ increased by $B_P$. Within a block of actual length $b\le B_P$, let
\[
 J_P=\#\{P+1\le j<P+b:s_{j+1}\ne F(s_j,y_j)\}.
\]
Cross-block departures need no charge. Say $F$ is \emph{unichain} if the graph with edges $s\to F(s,y)$ has just one closed strongly connected component. Transient states and periodicity are allowed.

\begin{theorem}[One pass]\label{th:main}
For fixed $d,m,M_0,T$ there is a sequential predictor $\widehat p$ independent of $n$ and of the choice of unichain $F$ such that, on every path, simultaneously for all such rules,
\begin{equation}\label{eq:main}
 \log\frac{\sup_{f\in\mathcal F} L_n(f)}{L_n(\widehat p)}
 \ \le\ C\left(\log^3(2n)+\sum_P\frac{J_P^2}{P}\right).
\end{equation}
It uses $O(\log^2(2n))$ real operations and registers per step, counting exponentiation as an elementary operation. There is also a rational version satisfying the bound with $\mathrm{polylog}(2n)$ bit operations per step and $\mathrm{polylog}(2n)$ working bits.
\end{theorem}

The choice of feedback rule enters only the proof. In particular, $O(\sqrt P\log(2P))$ changes in each block leave the order of the guarantee unchanged. The worst case of unrestricted inputs can make the second term linear. We make no claim of optimality in $J_P$.

\begin{corollary}\label{cor:word}
On a single word the regret is $O(\log^3(2n))$. For $m\ge10$, fixed $T>0$ and sufficiently large fixed $M_0$, this matches the minimax order even against a single uniform head, by the lower bound of \cite{word}. For exact feedback the upper bound extends to every fixed finite rule, including those with multiple closed components, if the rule is known. The bound also holds with a finite mixture over all rules.
\end{corollary}

No guarantee here concerns the absolute difficulty of generating a word. The probability assigned by the best reader may itself be very small. For binary words the one-layer optimum in \cite{word} is smaller and our general construction need not be rate optimal.

\smallhead{Proof map.}
We use two estimates for a block against every comparator. Write $g$ for its deterministic transition curve, $u$ for a common online base and $M$ for the sum of squared differences of their forecasts at the observed states. Write $U_u,V_u$ for first and second ordered residual statistics defined below. Up to constants, the estimates are
\begin{align*}
 \log (L_b(f)/L_b(u)) &\le C\log^2(2P)-cM+
        C(U_u^2+V_u+J_P^2+bM)/P,\\
 \log (L_b(\widehat p)/L_b(u)) &\ge c_0(U_u^2+V_u)/B_P-C\log(2P).
\end{align*}
Making $\delta$ small absorbs both $bM/P$ and the residual statistics. All estimates hold for a final incomplete block. We give the proof in an order that isolates the network-specific input.

\section{The structural input}\label{sec:structure}
We work conditionally on any old prefix of length $P$. Suppress $P$ in row indices inside a block, so $(s_i,y_i)$ refers to global row $P+i$ and $t_i=i/P$. Write $B_*=B_P$, $J=J_P$. Constants are independent of the prefix, the reader, its width and depth, and all sufficiently small $\delta$. We may maximize them over the finite list of unichain rules. Use the variation norm
\[
 \nm{a}_{\rm BV}=\nm{a_1}+\sum_{i=1}^{b-1}\nm{a_{i+1}-a_i}.
\]
It bounds the sup norm and is submultiplicative for compatible products. For a positive $d$-by-$m$ probability table $g$, define
\[
 K_g(s,c)=\sum_{y:F(s,y)=c}g_{sy},\qquad
 \pi_g K_g=\pi_g,\quad \pi_g\mathbf1=1.
\]
The stationary row is unique by the hypothesis on $F$.

For every state $s$ we pass a hypothetical query from lookup $e_s$ through the network at row $i$, holding the source lists fixed to the actual hidden vectors through that row. This convention includes the actual self source even for a counterfactual query. Write $p_{i,sy}$ for the resulting probabilities. At $s=s_i$ they are the reader's forecasts.

\begin{lemma}[Analytic reference and discrepancy]\label{lem:analytic}
There are constants $r>0$, $\lambda>0$ such that every reader and old prefix admit a table $g(t)$ analytic and uniformly bounded on $|t|<r$. On $[0,r/2]$ it is stochastic with entries at least $\lambda$. Its reference logits $\log(g_{sy}/g_{sm})$ are uniformly bounded analytic functions on the disk, shrinking $r$ if necessary. For $B_*/P\le r/4$, set
\[
 E_{ic}=\sum_{v=1}^i\ind_{\{s_v=c\}}-P\int_0^{t_i}\pi_{g(t)}(c)\,\ud t,\qquad
 D_*=\max_{i,c}|E_{ic}|.
\]
There are coefficients, allowed to depend on the realized path, with
\begin{align}
 p_{i,sy}-g_{sy}(t_i)&=P^{-1}\sum_c A_{i,c}^{sy}E_{ic}+R_i^{sy},
 \label{eq:struct}\\
 \nm{A_{\cdot,c}^{sy}}_{\rm BV}&\le C,\qquad
 \nm{R^{sy}}_{\rm BV}\le C(1+D_*)/P. \nonumber
\end{align}
\end{lemma}

This is the structural argument of \cite{word}, used for each reader individually. Appendix~\ref{app:struct} gives the details for general feedback. The density used to generate the curve is the stationary distribution of $K_g$, even when the data never follow that kernel. The only new algebraic condition on $K_g$ is the simplicity of its stationary eigenvalue. The variation estimate, stronger than a pointwise error bound, is essential below.

\section{A deterministic likelihood inequality}\label{sec:path}
For a sequence of probability vectors $q_i$, write $a=(s,y)$ for one of $dm$ coordinates and put
\[
 d_i^a(q)=\ind_{\{s_i=s\}}\big(\ind_{\{y_i=y\}}-q_i(y)\big),\qquad
 S_j^a(q)=\sum_{i\le j}d_i^a(q).
\]
For a table curve $g$ use $q_i=g_{s_i,\cdot}(t_i)$. With $S_0=0$ define
\begin{equation}\label{eq:statistics}
 U_q=\max_{j,a}|S_j^a(q)|,\qquad
 V_q=\max_{j,a,e}\left|\sum_{i\le j} S_{i-1}^a(q)d_i^e(q)\right|
\end{equation}
over all prefixes of the block being scored. The order of the two coordinates matters. Throughout we use the summation-by-parts bound
\[
 \left|\sum_{i\le b} h_i v_i\right|\le
 2\nm h_{\rm BV}\max_{j\le b}\left|\sum_{i\le j}v_i\right|.
\]

\begin{lemma}[From visits to ordered errors]\label{lem:visits}
For the reference curve of Lemma~\ref{lem:analytic},
\begin{equation}\label{eq:lift}
 \log\frac{L_b(f)}{L_b(g)}\le
 \frac{C}{P}\left(b+J^2+U_g^2+V_g\right).
\end{equation}
Here and below $L_b$ uses only rows in the current block.
\end{lemma}
\begin{proof}
For state $c$ put $K(t)=K_{g(t)}$, $\pi(t)=\pi_{g(t)}$ and solve
\[
 w(t)=(I-K(t)+\mathbf1\pi(t))^{-1}(\mathbf e_c-\mathbf1\pi_c(t)).
\]
This function and its derivative are uniformly bounded by compactness and the simple eigenvalue condition, as detailed in Appendix~\ref{app:struct}. It satisfies $(I-K)w=\mathbf e_c-\mathbf1\pi_c$. Put $w_v=w(t_v)$ and $h_v^{sy}=w_v(F(s,y))$. For $v<i$,
\begin{align*}
 \ind_{\{s_v=c\}}-\pi_c(t_v)
 &=w_v(s_v)-w_v(s_{v+1})+
 \sum_a h_v^a d_v^a(g)+\xi_v,\\
 \xi_v&=w_v(s_{v+1})-w_v(F(s_v,y_v)).
\end{align*}
The sum of $|\xi_v|$ is at most $CJ$. The first difference sums to a bounded boundary term plus bounded time variation. Replacing the stationary integral by a sum costs $O(b/P)$ and the last row contributes $O(1)$. Thus
\[
 E_{ic}=\sum_a h_i^a S_{i-1}^a(g)+B_{ic}+C_{ic},
 \quad \nm{B_{\cdot c}}_{\rm BV}\le C(J+U_g),
 \quad \max_i|C_{ic}|\le C.
\]
Indeed the time adjustment in the weighted sum is
$\sum_{v<i}(h_v^a-h_{v+1}^a)S_v^a(g)$, of variation at most $C U_g$, and $\sum_{v<i}\xi_v$ has variation at most $CJ$. We only need a sup bound for the boundary term $C_{ic}$. In particular $D_*\le C(1+J+U_g)$.

By $\log x\le x-1$ and the zero sums of the row differences,
\[
 \log\frac{L_b(f)}{L_b(g)}
 \le \sum_{i,s,y}\frac{p_{i,sy}-g_{sy}(t_i)}{g_{sy}(t_i)}d_i^{sy}(g).
\]
Insert \eqref{eq:struct}. The denominator's reciprocal has bounded variation. The leading terms $h_i^a S_{i-1}^a d_i^{sy}$ contribute at most $CV_g/P$ by summation by parts. The $B$ and $R$ terms contribute at most $C(1+J+U_g)U_g/P$ by the same inequality. The boundary term costs at most $Cb/P$ by absolute summation. This proves \eqref{eq:lift}.
\end{proof}

\begin{lemma}[Changing the reference]\label{lem:sub}
For arbitrary forecasts $u_i$ put $M=\sum_{i\le b}\nm{u_i-g_{s_i,\cdot}(t_i)}_2^2$. Then
\[
 \log\frac{L_b(f)}{L_b(g)}
 \le \frac{C}{P}\left(b+J^2+U_u^2+V_u+bM\right).
\]
\end{lemma}
\begin{proof}
Write $d_i(g)=d_i(u)+a_i$ and $A_j=\sum_{i\le j}a_i$. Set $H=\sum_{i\le b}\nm{a_i}_\infty\le\sqrt{bM}$. We have $U_g\le U_u+H$. In the expansion of each ordered sum the terms involving $S(u)$ against $a$ cost at most $U_u H$, those involving $A$ against $a$ cost at most $H^2$, and $A_{i-1}$ against $d_i(u)$ costs at most $2H U_u$ by summation by parts. The result follows from Lemma~\ref{lem:visits}.
\end{proof}

This replacement permits all predictors in the next two sections to use a single observable stream of residuals. The price $bM/P$ will be absorbed by the loss comparison itself.

\section{Fitting the reference with curvature to spare}\label{sec:fit}
Set $k=\lceil 3\log_2(2P)\rceil$ and
\[
 \phi_i=(1,i/B_*,\ldots,(i/B_*)^k)^\T.
\]
There is a matrix $W_{*,s}$ of size $(m-1)\times(k+1)$ for each state, of bounded Frobenius norm, whose output on $\phi_i$ approximates all $m-1$ reference logits relative to the last outcome to $O(P^{-2})$. Indeed, expand the analytic logits at zero and multiply the coefficient of degree $j$ by $(B_*/P)^j$. Cauchy's estimate on radius $r/2$ gives coefficient bounds $C2^{-j}$ for $\delta\le r/4$. Choose an integer $R$ at least one above a uniform bound on the polynomial logits. All these constants can be kept fixed on decreasing $\delta$.

Maintain separate matrices $W=0$ and $A=I$ initially for each state. Only the observed state's matrices are used and updated. Write $\phi=\phi_i$, and $\ell_y(z)=\log(1+\sum_{c<m}\exp z_c)-z_y$ with $z_m=0$. On $[-R,R]^{m-1}$ the Hessian of $\ell_y$ dominates $\lambda_0 I$ with $\lambda_0=e^{-4R}/m^2$. Indeed the softmax probabilities are at least $e^{-2R}/m$ and the variance of any vector extended by a zero last component includes all pairs with that last component. Choose $0<\gamma\le\lambda_0/2$.

\smallhead{Prediction and update.}
With clipping coordinate by coordinate, compute
\begin{align}
 z&=\operatorname{clip}_{[-R,R]}(W\phi),&
 W^c&=W+(z-W\phi)\frac{(A^{-1}\phi)^\T}{\phi^\T A^{-1}\phi},
 \label{eq:clip}\\
 u_i&=\operatorname{softmax}(z,0),&
 A^+&=A+\gamma\phi\phi^\T. \nonumber
\end{align}
Once $y_i$ arrives put $v=\nabla\ell_{y_i}(z)$ and
\begin{equation}\label{eq:newton}
 W^+=W^c-v((A^+)^{-1}\phi)^\T .
\end{equation}
Use $(A^+,W^+)$ at the next visit. Projecting only on the constraint for the current example follows the approach of \cite{luo}. The construction is a bounded-logit online Newton method \cite{hazan,agarwal}. Small curvature constants can be expensive in finite samples.

\begin{lemma}\label{lem:credit}
The base satisfies
\[
 \log\frac{L_b(g)}{L_b(u)}\le C\log^2(2P)-cM
\]
simultaneously for all reference curves as above, with $c>0$ independent of $\delta$.
\end{lemma}
\begin{proof}
Write $\nm{D}_A^2=\tr(DAD^\T)$ and $W_*=W_{*,s_i}$. For a given target vector $W^c\phi$ the minimum $A$-distance update is the rank-one displacement in \eqref{eq:clip}. Its squared cost is the Euclidean squared output displacement divided by $\phi^\T A^{-1}\phi$. Thus clipping is the metric projection onto the output box preimage. It cannot increase distance to $W_*$. Put $z_*=W_*\phi$. Expanding \eqref{eq:newton} and applying strong convexity gives
\begin{align*}
 2(\ell_{y_i}(z)-\ell_{y_i}(z_*))
 &\le 2 v^\T(z-z_*)-\lambda_0\nm{z-z_*}_2^2\\
 &\le \nm{W-W_*}_A^2-\nm{W^+-W_*}_{A^+}^2\\
 &\quad+\nm v_2^2 \phi^\T(A^+)^{-1}\phi
       -(\lambda_0-\gamma)\nm{z-z_*}_2^2 .
\end{align*}
The potential telescopes on visits to each state. Gradients are bounded. For $h=\phi^\T A^{-1}\phi$ the leverage is $h/(1+\gamma h)\le\gamma^{-1}\log(1+\gamma h)$. The logarithms sum to $\log\det A_{\rm last}\le(k+1)\log(1+\gamma b)$ per state by the determinant lemma and trace bound. The loss comparison with the polynomial costs $O(bP^{-2})$ to replace its logits by the reference. Finally the Lipschitz bound for softmax gives $M\le C\sum_i\nm{z-z_*}_2^2+CbP^{-4}$. Retaining the negative term proves the lemma.
\end{proof}
\section{A correction with finitely many weights}\label{sec:correction}
Keep the base learner running on the actual states and labels. In particular all its residuals use $u$, including when the forecast sent to the user differs from $u$. Start with equal weights on one uncorrected path and $2(dm)^2$ active paths indexed by $a,e$ and $\sigma\in\{+1,-1\}$. Write $d_i^e(u;y)$ for the residual at candidate outcome $y$. Each active path multiplies $u_i(y)$ by
\begin{equation}\label{eq:factor}
 f_i^{a,e,\sigma}(y)=1+\frac{\sigma\beta}{B_*} S_{i-1}^a(u)d_i^e(u;y),\qquad
 \beta=1/16 .
\end{equation}
This factor lies in $[1-\beta,1+\beta]$ and has mean one under $u_i$. The uncorrected path has factor one. Forecast the weighted average of these distributions. After observing $y_i$, multiply each weight by its factor at $y_i$ and normalize. Transfer a fraction $1/(2B_*)$ of each updated active weight to the uncorrected path. Update $S$ and the base. All weights and the cumulative residuals start afresh at each block.

\begin{lemma}[Payment for ordered errors]\label{lem:pay}
The corrected forecasts satisfy, at every $1\le b\le B_*$,
\[
 \log\frac{L_b(\widehat p)}{L_b(u)}
 \ge c_0\frac{U_u^2+V_u}{B_*}-C_{m,d}\log(2B_*)
\]
for a numerical $c_0>0$.
\end{lemma}
\begin{proof}
The procedure mixes paths that follow a factor through a random cut and revert to the base forever after the cut. Through row $b$ the mixture contains every active product stopped after any $1\le j\le b$ with mass at least $1/(4B_*[1+2(dm)^2])$, since $(1-1/(2B_*))^{B_*}\ge1/2$. This equality of sequential and path mixtures follows by induction with the nonnegative weight update. Each prefix product can therefore be claimed at cost $O_{m,d}(\log(2B_*))$.

For the maximizing time, pair and sign of $V_u$, the logarithm of the product is at least
$\beta V_u/B_*-\beta^2 U_u^2/B_*$ by $\log(1+x)\ge x-x^2$ on $|x|\le1/2$. For the maximizing time and coordinate of $U_u$, use $e=a$ and the positive sign. Since
\[
 2\sum_{i\le j} S_{i-1}^a d_i^a=(S_j^a)^2-\sum_{i\le j}(d_i^a)^2,
\]
the log product is at least $(\beta/2-\beta^2)U_u^2/B_*-\beta/2$. The maximum is at least the average. Both coefficients in that average are positive.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main} in real arithmetic]
Apply Lemmas~\ref{lem:sub}, \ref{lem:credit} and \ref{lem:pay}. The contribution from $M$ has coefficient at most $C B_*/P-c$ and the contribution from $U_u^2+V_u$ has coefficient at most $C/P-c_0/B_*$. Choose a fixed dyadic $\delta\le\min(1,r/4)$ sufficiently small that both are nonpositive. Each block costs at most $C(\log^2(2P)+J_P^2/P)$. Begin with uniform forecasts until $P\ge\lceil 2/\delta\rceil$. Then $P$ grows by a factor of at least $1+\delta/2$ between successive blocks. Sum over $O_\delta(\log(2n))$ blocks. The constants can be uniform for all unichain rules on the given finite spaces and the algorithm uses none of their edges.

Updating $A^{-1}$ uses the rank-one inverse identity with denominator $1+\gamma\phi^\T A^{-1}\phi$. The matrix computations cost $O((k+1)^2+m(k+1))$ per row. The main storage is $O(d((k+1)^2+m(k+1))+(dm)^2)$. The correction needs only a fixed number of operations for fixed $d,m$. The learner stores no reader parameters, activations or old word.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:word}]
The word rule is unichain and has $J_P=0$. For an arbitrary fixed rule with exact feedback, restart on observing a change of strongly connected component, using the total old length $P$ at each restart. Along the path there are at most $d-1$ changes. In any segment inside one component choose a modified rule that redirects all exits to a state inside that component and all outside states to it. This rule is unichain and agrees on every transition internal to the segment. The last outcome before a change is scored by the old learner and needs no agreement with its successor. Each truncated block is covered by the same proof. Reader histories are never truncated. The number of extra restarts is bounded. A uniform mixture over the at most $d^{dm}$ rules costs at most $dm\log d$ extra nats. Its updates admit the mass rounding below.
\end{proof}
\section{Finite precision and a choice without known bounds}\label{sec:bits}
We give details because storing an exact product of rational likelihoods can itself take linear space. The rational predictor has its own regret proof. It need not stay close to a real-valued coefficient path for an entire block.

\smallhead{Linear algebra.}
Take dyadic $\gamma$ and $\delta$. Use exact $\phi_i$ throughout. Clearing denominators in $A$ takes a common multiplier $2^q B_*^{2k}$ with $q$ fixed from $\gamma$. Entries before clearing are $O(P)$, so after clearing they have $O(\log^2(2P))$ bits. Determinant bounds on minors give $O(\log^3(2P))$ bits, also for the systems with right-hand side $\phi_i$ after clearing. Recompute the two required solves using fraction-free elimination. The matrices are positive definite and the projection denominator is positive. Thus the projection and each temporary rational computation have polynomial logarithmic bit complexity when the stored $W$ has such entries.

\smallhead{Rounding the base.}
Choose a reciprocal power of two $\eta$ with $(2P)^{-10}/2<\eta\le (2P)^{-10}$. Store $W$ on the grid of mesh $\eta$. Compute the projected logits at the stored matrix exactly. Approximate softmax at these logits by a probability vector $\widetilde u$ on this grid to $O_m(\eta)$, for example by truncating the exponential Taylor series at $O_R(\log(2P))$ terms with sufficient guard bits, normalizing and rounding the first $m-1$ coordinates. The last coordinate is determined by the others. All probabilities are bounded below uniformly for sufficiently large $P$ by the fixed box. A finite initial segment can use uniform probabilities. Use $\widetilde u$ for forecasting, residuals and the gradient, and round $W^+$ entrywise after \eqref{eq:newton}.

Relative to the one-step exact update from the stored matrix, the perturbation in $A^+$ norm is $O(\eta P(k+1))$. Indeed the gradient error is $O_m(\eta)$, its displacement uses leverage at most $1/\gamma$, and the final grid error has Frobenius norm $O_m(\eta\sqrt{k+1})$ with $\nm{A^+}_{\rm op}\le1+\gamma P(k+1)$. To bound accumulated matrix size, projection cannot increase distance to zero in the $A$ norm. Switching to $A^+$ adds only $\gamma\nm z_2^2$ to its square, and the Newton step adds $O_\gamma(1)$ to the norm. Consequently stored norms are $O(P)$ by induction. Since $A\succeq I$, entries on the grid take $O(\log(2P))$ bits. The comparator's $A$ norm is also $O(P)$. The one-step squared-potential error is therefore $O(\eta P^2(k+1))$. Summed over a block this is bounded. The log loss and squared probability distances change by $O(\eta)$ per step at these logits. Lemma~\ref{lem:credit} holds with changed constants for the computed forecasts.

\smallhead{Rounding the mixture.}
The running residuals share a denominator $1/\eta$. Compute the mixture row and the next normalized masses including transfers exactly from the stored state. For each next mass $w_j$ replace it by $\eta(\lfloor w_j/\eta\rfloor+1)$ and normalize the resulting vector again. With $K$ states each resulting mass is at least $w_j/(1+K\eta)$. Multiply these inequalities by the assigned likelihood through the current time. Nonnegativity of the unnormalized forward updates implies by induction that the rounded scheme assigns likelihood at least $(1+K\eta)^{-b}$ times the exact stopped mixture built on the \emph{same computed base}. This argument controls even paths of extremely small weight. The extra loss is bounded. Stored masses have a common denominator at most $1/\eta+K$ and each temporary calculation has polynomial logarithmic bit size. This finishes the bit assertion in Theorem~\ref{th:main}. For a finite outer mixture use a grid of order $(2j)^{-10}$ at global row $j$ and sum its rounding costs.

\begin{proposition}[A single algorithm for all finite envelopes]\label{prop:adapt}
For fixed alphabets one predictor with no input $M_0,T$ achieves $O_{d,m,M_0,T}(\log^3(2n))$ on every exact unichain feedback path for each finite pair of bounds. It requires only polynomial logarithmic time and space per row in the bit model.
\end{proposition}
\begin{proof}
Mix over integers $a,l\ge1$ with mass $2^{-a-l}$, using $\delta=2^{-a}$, $R=l$ and $\gamma=2^{-6l-2\lceil\log_2 m\rceil-2}$. Keep each rule uniform until it has $P=2^{a+l}$ old rows. A fixed sufficiently large $l$ works for the reference logits, then a fixed sufficiently large $a$ works for the absorption. Finite initial losses and the cost $(a+l)\log 2$ are constants for this choice.

At row $j$ only $O(\log^2(2j))$ rules have started. Pool all sleeping mass and split it at each activation in the proportions of the original priors. These are rational since the total prior on level $a+l=h$ is $(h-1)2^{-h}$. Apply the outer mass rounding just described, with summable error even for this number of states. Every active $l$ is at most $\log_2 P$ at a block start. Thus $e^{-2l}/m$ and $\gamma$ are inverse polynomial or larger in $P$ for fixed $m$. Use a finer base mesh, for instance $(2mP)^{-30}$ rounded down to a reciprocal power of two, with uniformly positive rounded rows. Computing the exponentials to the required absolute precision for $|z|\le\log_2 P$ still takes $O_m(\log(2P))$ Taylor terms with an enlarged constant. Projection, gradients and updates have at most polynomial magnitude by the same bounds with $1/\gamma$ polynomial. Each activated rule therefore has polynomial logarithmic bit cost. Only the performance of the fixed successful pair is needed. Products of denominators within a single outer step still have polynomial logarithmic bit length.
\end{proof}
\section{From feedback to balanced flows}\label{sec:flow}
The condition tying inputs and labels can be relaxed considerably. The proof can use an unknown table selected after seeing the block. A second logistic regression takes the place of all the signed factors, without estimating that table.

Let $H_{sy}$ be a probability row on $\mathcal S$ for each pair $(s,y)$. It represents a possible law of the next state. On a block let $n_j^{sy}$ count occurrences of the pair through row $j$ and put
\begin{equation}\label{eq:balance}
 Z_j^c(H)=\sum_{s,y} n_j^{sy}\big(\ind_{\{s=c\}}-H_{sy}(c)\big),
 \qquad J_P(H)=\max_{j\le b,c}|Z_j^c(H)|.
\end{equation}
This compares actual visits with incoming mass under a candidate transition rule. It does not require frequencies to agree separately on each type of transition. For $H_{sy}$ a point mass at $F(s,y)$, telescoping gives $J_P(H)\le1+J_P$ with $J_P$ from Section~\ref{sec:model}.

For a fixed $0<\kappa\le1$, let $\mathcal K_\kappa$ contain all such tables for which the graph with edges $s\to c$ whenever some $H_{sy}(c)>0$ is unichain and all positive entries are at least $\kappa$. Also include every constant table $H_{sy}=\rho$ for a single probability row $\rho$, with no lower bound on its entries.

\begin{theorem}[Balance at every prefix]\label{th:flow}
There is a predictor using two online logistic regressions with the time and storage bounds of Theorem~\ref{th:main} such that, on every path,
\begin{equation}\label{eq:flow}
 \log\frac{\sup_{f\in\mathcal F} L_n(f)}{L_n(\widehat p)}
 \le C_\kappa\left(\log^3(2n)+
 \sum_P\frac{\inf_{H\in\mathcal K_\kappa} J_P(H)^2}{P}\right).
\end{equation}
The table may change arbitrarily between blocks. The predictor uses neither $H$ nor the discrepancies. Its fixed parameters, including $\delta$, may depend on $\kappa$ and the original class bounds.
\end{theorem}

For example, suppose within each block every prefix of length $j$ has counts within $O(\sqrt P\log(2P))$ of $j\rho$ for some common $\rho$ on that block. Then \eqref{eq:flow} is $O(\log^3(2n))$, for \emph{every} label sequence, with no independence requirement. Any concatenation of permutations of a fixed alphabet satisfies the condition with bounded error. The cost of separate input and label streams therefore depends on which input orders can be used. This statement covers even labels chosen with advance knowledge of the whole input list.

\subsection{A new decomposition of visits}
Fix one table for the analysis and define $K_g(s,c)=\sum_y g_{sy}H_{sy}(c)$. Lemma~\ref{lem:analytic} remains valid. For each support graph, positive edges of $K_g$ are bounded below by $\lambda\kappa$, giving the required compact family with a simple stationary eigenvalue. There are finitely many graphs. For a constant table $K_g=\mathbf1\rho$ the eigenvalue remains simple for every $\rho$ in the closed simplex. The rest of the analytic argument is unchanged.

Write $J_H=J_P(H)$, $Z_0=0$, and
\[
 W_q(H)=\max_{j,c,e}\left|\sum_{i\le j} Z_{i-1}^c(H)d_i^e(q)\right|.
\]
The Poisson solution of Lemma~\ref{lem:visits} now gives an exact identity for every choice of $H$, with no assumption that its transition probabilities generated the data. With $w_i=w(t_i)$ and $\Delta Z_i=Z_i-Z_{i-1}$, it reads
\[
 \ind_{\{s_i=c\}}-\pi_c(t_i)
 =\sum_l w_i(l)\Delta Z_i^l+
 \sum_{s,y}(H_{sy}w_i)d_i^{sy}(g).
\]
Indeed the first sum is $w_i(s_i)-H_{s_i y_i}w_i$, and the second is $H_{s_i y_i}w_i-(K_g(t_i)w_i)_{s_i}$. Partial summation up to $i-1$ yields the two leading terms $\sum_l w_i(l)Z_{i-1}^l$ and $\sum_{s,y}(H_{sy}w_i) S_{i-1}^{sy}(g)$, a remainder of variation norm $O(J_H+U_g)$, and the same bounded last-row and quadrature errors as before.

Consequently the proof of Lemma~\ref{lem:visits} applies with $J$ replaced by $J_H$ and an additional $C_\kappa W_g(H)/P$. In changing reference we have $W_g(H)\le W_u(H)+J_H\sqrt{bM}$ because $Z$ depends only on the realized counts and the fixed table. Thus
\begin{equation}\label{eq:extra}
 \log\frac{L_b(f)}{L_b(g)}
 \le \frac{C_\kappa}{P}\left(b+J_H^2+U_u^2+V_u+W_u(H)+bM\right).
\end{equation}

\subsection{One regression for every possible table}
Keep the base $u_i$ of Section~\ref{sec:fit}. In a second copy of the same update, use one set of matrices per state and the features
\[
 \psi_i=(1,\,S_{i-1}(u)/B_*,\, n_{i-1}/B_*)^\T.
\]
Clip the $m-1$ outputs to $[-1,1]$, set the last to zero, and call these outputs $z$. Use adjusted predictions
\[
 r_i(y)=\frac{u_i(y)\exp(z_y)}{\sum_l u_i(l)\exp(z_l)}.
\]
The gradient for this copy uses $r_i$ in place of $u_i$. The offset $u_i$ is held fixed during the step. Its uniform floor implies a uniform floor on $r_i$, so the proof of Lemma~\ref{lem:credit} applies with a possibly smaller fixed curvature parameter. For example take $\gamma_2\le e^{-4R-4}/(2m^2)$. Thus on every prefix the second copy loses at most $O(\log(2B_*))$ more than any fixed bounded-norm linear gain on $\psi$ staying within the box. The dimension $1+2dm$ is constant. This is a comparison on features generated by the \emph{base}, which all alternatives share.

Start with mass one half each on $r$ and $u$. Update by the assigned likelihoods and transfer fraction $1/(2B_*)$ of the remaining active mass to $u$ after each step. Both regressions continue to update on the actual data. As in Lemma~\ref{lem:pay}, the resulting predictor competes with $r$ stopped on any prefix to within $O(\log(2B_*))$ nats. Combining, one may compare to \emph{any} allowed fixed gain on \emph{any} prefix followed by the base. This is where the learner avoids a search over transition tables.

\begin{proof}[Proof of Theorem~\ref{th:flow}]
Choose a residual coordinate $e=(s,y)$, a sign $\sigma$ and a scalar sequence $X_{i-1}$ equal to either $S_{i-1}^a(u)$ or $Z_{i-1}^c(H)$. At state $s$ add just $\sigma\beta X_{i-1}/B_*$ to logit $y$, and elsewhere add zero. For $y=m$ subtract this gain from all logits to return the last to zero. These are allowed linear gains by \eqref{eq:balance}, with uniformly bounded coefficients and $|X_{i-1}|\le B_*$.

On each row Hoeffding's lemma applied to the outcome indicator under $u_i$ lower bounds the gain over the base by
\[
 \frac{\sigma\beta X_{i-1}d_i^e(u)}{B_*}
 -\frac{\beta^2 X_{i-1}^2}{8B_*^2}.
\]
Choose the three comparisons at maximizing prefixes for $U_u,V_u,W_u(H)$, respectively. For the first use the self-product as in Lemma~\ref{lem:pay}. Before comparison costs their gains are bounded below respectively by
\begin{align*}
 &(\beta/2-\beta^2/8)U_u^2/B_*-\beta/2,\\
 &\beta V_u/B_*-\beta^2 U_u^2/(8B_*),\\
 &\beta W_u(H)/B_*-\beta^2 J_H^2/(8B_*).
\end{align*}
The average is at least $c(U_u^2+V_u+W_u(H))/B_*-C(1+J_H^2/B_*)$. Pay the logarithmic costs once. Combine with \eqref{eq:extra} and Lemma~\ref{lem:credit}, and choose $\delta$ sufficiently small as in Theorem~\ref{th:main}. The remaining charge is $O_\kappa(\log^2(2P)+J_H^2/P)$ since $B_*\ge\delta P/2$. Minimize separately on every block and sum.

For bit complexity use the rational base already constructed. The new features have a common denominator dividing $B_*/\eta$. The second Gram matrix has constant dimension and rational entries of $O(\log(2P))$ bits for fixed dyadic $\gamma_2$. Use the computed base probabilities as exact offsets in the normalized exponential formula and round the second forecast on the same grid. For sufficiently large $P$ the computed base floor is at least half its exact lower bound, so reduce $\gamma_2$ by a further factor of four. Projection, coefficient rounding, leverage estimates and the one-step potential error bound of Section~\ref{sec:bits} apply again, as do the two-state mass rounding inequalities. The tilt comparison is against the same computed base and uses its actual residuals, so there is no accumulation of errors from comparing two different feature sequences.
\end{proof}

\subsection{Random inputs and arbitrary labels}
\begin{corollary}\label{cor:stoch}
Suppose each successor is drawn conditionally on the entire past through the current label from $H_{s_i y_i}$ for an unknown fixed $H\in\mathcal K_\kappa$. Labels may be chosen adversarially after seeing the forecast. With probability at least $1-\alpha$ the regret is at most
\[
 C_\kappa\big(\log^3(2n)+\log(1/\alpha)\big)
 \quad\text{simultaneously for all }n\ge1.
\]
For exogenous Markov states, including independent identically distributed inputs, one event of this probability covers all possible label strings, even those chosen after seeing all the inputs. Expected regret at any fixed horizon is $O_\kappa(\log^3(2n))$.
\end{corollary}
\begin{proof}
For each full planned block let
\[
 X=B_*^{-1}\max_{j\le B_*,c}
 \left|\sum_{i=1}^j
  (\ind_{\{s_{i+1}=c\}}-H_{s_i y_i}(c))\right|^2 .
\]
Using the successor beyond a block is purely for the probabilistic analysis. The sums have bounded martingale increments and differ from \eqref{eq:balance} by at most one at each prefix. Conditional on the data through the entering state, maximal Azuma and a union bound give $\Pr(X>x)\le2d\exp(-x/2)$. Integrating gives a conditional bound $\E e^{X/4}\le1+2d$. Hence the product over completed blocks of $e^{X/4}/(1+2d)$ is a nonnegative supermartingale. By Ville's inequality, with probability $1-\alpha$ or greater,
\[
 \sum_{j=1}^k X_j\le4k\log(1+2d)+4\log(1/\alpha)
 \quad\text{for all }k .
\]
The last partial block is dominated by its corresponding full-block maximum. Use $J_P(H)^2\le2+2B_*X$ and Theorem~\ref{th:flow}. Integrating the tail gives the expectation. For an exogenous state-only law take the state filtration alone. The event then depends only on the input string and the deterministic theorem handles every label sequence on it.
\end{proof}

There is a distinction between the corollary and the pathwise statement. In the stochastic setting one could try to predict the joint label and successor, then use a likelihood-ratio argument on the successor conditional under its true sampling law. Such an argument alone gives no deterministic guarantee from prefix counts. Perfect alternation has bounded pooled discrepancy but a predictor of successors can gain linearly over a fair coin. Theorem~\ref{th:flow} charges only the discrepancy on that input path.
\section{What a smooth transition curve can miss}\label{sec:area}
The directed signal is a second-order path statistic. For increments $v_i$ and partial sums $X_i$, the antisymmetric part of the degree-two path signature has entries $\frac12\sum_i(X_{i-1}^a v_i^e-X_{i-1}^e v_i^a)$. This discrete L\'evy area changes sign on reversing a closed path. The ordered products in $V$ retain this information even when the terminal counts agree. The construction below uses oriented loops to isolate that effect.

A deterministic reference is central to the proof. Can a mixture of such references replace the full method? Consider the following conditional block experiment, on symbols $0,1,2$. Let $L$ be a multiple of 72, let $b=L^2$, and supply an old balanced prefix of length $P=ab$ for a fixed integer $a\ge1$. Only the next $b$ transitions are scored. The first new symbol is zero. Write $L_b(0)$ for the uniform likelihood and $u^0$ for the uniform forecast.

\begin{theorem}[Balanced words with a directed signal]\label{th:area}
There are words with exactly $b/9$ transitions of each ordered type in the block, for which all of the following hold.
\begin{enumerate}
 \item For every deterministic transition curve $q_{xy}(i/b)$ with positive entries whose log entries have first and second derivatives bounded by a fixed $H$,
 \[
 \log (L_b(q)/L_b(0))\le C_H .
 \]
 The same holds for any probability mixture of such curves.
 \item A fixed one-layer uniform reader satisfies
 \[
 \log (L_b(f)/L_b(0))=\tfrac{L}{6}\log(1+1/a)+O_a(1).
 \]
 \item $U_{u^0}^2/b=O(1)$ and $V_{u^0}/b=\Theta(L)$.
\end{enumerate}
\end{theorem}
\begin{proof}
Put $\pi=(1,1,1)^\T/3$, $v=(1,0,-1)^\T$, $w=(0,1,-1)^\T$. Take $L/8$ periods of eight phases, each phase of length $L$. The successive directions are
\[
 v,\ w,\ -v,\ -w,\ -v,\ -w,\ v,\ w.
\]
In direction $d$ concatenate $L/18$ copies of a directed Euler tour starting and ending at zero with edge multiplicity $2+d_x+d_y$ from $x$ to $y$. Indeed these are nonnegative integers with matching in- and out-degrees, and the graph is connected in both directions. Each tour has 18 edges. Concatenation identifies the last vertex with the next starting vertex. A uniformly chosen edge of this tour has distribution
\[
 \pi\pi^\T+(d\pi^\T+\pi d^\T)/6,
\]
with both marginals $\pi+d/6$. Every period is balanced in edges and vertices. Thus $U_{u^0}=O(L)$ and $V_{u^0}\le O(bL)$.

\smallhead{Smooth tests.}
Write $h_{xy}(t)=\log(3q_{xy}(t))$. The contribution at each step of the uniform edge measure is nonpositive by concavity of log. Replacing each edge by its tour measure in the sum against $h$ changes the answer by $O(H)$ over the entire block. On each tour the discrepancies sum to zero, so only the variation over $18/b$ matters. The remaining signed measure is linear in the direction. The sum of the directions in the first four phases is zero and the last four negate the first four in the same order. Consequently both the constant and linear terms in a Taylor expansion on a period cancel, including within-phase offsets. The total second-order remainder is $O(Hb(L/b)^2)=O(H)$. Averaging the likelihood bound proves the assertion for mixtures.

\smallhead{An actual attention head.}
Let $\Omega$ be skew-symmetric with $\Omega_{10}=\Omega_{21}=\Omega_{02}=1$. Then $\Omega\pi=0$ and $w^\T\Omega v=3$. Use logits $4\tanh(\Omega q_i)$ with $q_i$ the frequency vector through new input $i$ including the old rows. These are realized by uniform averaging of one-hot vectors, writing into fresh coordinates with $h=1$ and reading those with gain four. This uses fixed finite bounds.

Set $E_i=\sum_{j\le i}(\mathbf e_{x_j}-\pi)$ within the block. It is $O(L)$ and vanishes at period boundaries. As $q_i=\pi+E_i/(P+i)$, Taylor expansion of log-softmax and $\tanh$ gives the gain
\[
 4\sum_{i\le b}\frac{(\mathbf e_{x_{i+1}}-\pi)^\T\Omega E_i}{P+i}+O_a(1).
\]
The sum of squared perturbations is $O(bL^2/P^2)$. Replacing $x_{i+1}$ by $x_i$ changes the expression by $O_a(1)$ by summation by parts, since $E_i/(P+i)$ has total variation $O_a(1)$.

In a phase starting at $i_0$, $E_{i_0+j}=E_{i_0}+jd/6+O(1)$ from the bounded tour length. Over that phase the sum of the numerators without the factor four is
\[
 (Ld/6)^\T\Omega E_{i_0}+O(L).
\]
Indeed the fluctuation from the linear path is bounded, and the sum against $jd$ is $O(L)$ after using $d^\T\Omega d=0$ and the bounded partial sums of deviations from $d/6$. Each four-phase square contributes $2w^\T\Omega v\,L^2/36+O(L)$, hence a period contributes $L^2/3+O(L)$. Freezing denominators at period starts costs $O_a(bL^2/P^2)$ in total. The Riemann sum for $(P+i)^{-1}$ on a mesh of $8L$ gives the stated gain.

For the remaining lower bound take first $a$ sufficiently large. Uniform is the reader's own analytic reference, as constant uniform occupancy and forecasts solve the defining equations in Appendix~\ref{app:struct}. When the block is short enough Lemma~\ref{lem:visits} applies. Since $U_{u^0}^2=O(b)$, the gain forces $V_{u^0}\ge c bL$ for all large $L$. The statistic depends only on the new word and the uniform base, hence is identical for every $a$.
\end{proof}

In fact the signed pair mixture of Section~\ref{sec:correction} on the uniform base earns $\Omega(L)$ asymptotically at $B_*=b$ by Lemma~\ref{lem:pay}. Using only its diagonal factors would give $O(1)$ gain since each prefix log product is bounded above by $\beta(U_{u^0}^2+b)/(2b)$. The example rules out one smooth-only reduction and one restricted correction. An arbitrary learner that adapts its curves to observed labels, or uses longer contexts, lies outside the lower bound.
\section{Numerical checks and failure modes}
We separate arithmetic validation, a diagnostic tailored to Theorem~\ref{th:area}, and a separate test of polynomial time features. None estimates worst-case constants from typical performance. All computations used CPUs.

\smallhead{Implementation.}
The accompanying Python block predictor implements \eqref{eq:clip}--\eqref{eq:factor} in floating point. On 1,314 short prediction steps, direct Gram solves and explicit summation over stopping cuts agreed with the online calculation to within $2.7\cdot10^{-15}$ in the tested discrepancies. An independent C++ implementation on 5,184 ternary transitions agreed on cumulative base and pair scores within $10^{-8}$ nats. Additional exact-rational checks of a variant with centered logits and uniform cuts are documented separately. They test identities, without certifying the floating-point algorithm for arbitrarily long words.

\smallhead{Balanced tours.}
We used the directed construction with $a=1$ and fixed increasing-edge traversal, and repeated it with reversed orientation, with the second square reversed to cancel its area, and with only balanced tours. Table~\ref{tab:area} uses a uniform base to isolate the correction. The aligned alternative adds two paths that tilt the base proportionally to $\exp(\pm4(\Omega T_{i-1})_y/b)$, where $T_j$ sums outcome residuals over all states through row $j$. They have the same stopping probability, and share half the total prior mass. The matrix is chosen using the construction. This is an informed comparison.

\begin{table}[ht]
\centering\small
\caption{Balanced block, forward orientation. Last three columns give cumulative log gains over uniform in nats. Pairs uses \eqref{eq:factor} with $B_*=b$. Aligned includes the extra paths.}\label{tab:area}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$L$ & $U^2/b$ & $V/b$ & Reader & Pairs & Aligned\\
\midrule
72 & .01680 & .1251 & 9.92 & .000006 & 12.33\\
144 & .01449 & .1806 & 18.24 & .000016 & 24.31\\
288 & .01340 & .2917 & 34.88 & .000053 & 48.31\\
576 & .01287 & .5139 & 68.15 & .000197 & 96.30\\
1152 & .01260 & .9583 & 134.69 & .000760 & 192.30\\
\bottomrule
\end{tabular}
\end{table}

At $L=1152$ the opposite orientation gave 131.00 nats for the better sign of the reader. Canceling the area reduced this to 1.77 and balanced tours alone gave 1.54. All transition counts were identical. The general pair mixture was extremely weak at these lengths. The proof allows logarithmic overheads and arbitrarily small block fractions. The numerical experiment uses a full block relative to the old prefix.

\smallhead{A grid of betting scales.}
The factor in \eqref{eq:factor} uses a single scale. Replace its coefficient $\beta/B_*$ by each $t=2^j/(16B_*)$ for $0\le j\le\lfloor\log_2 B_*\rfloor$. Use equal initial weights across all paths including the one uncorrected path. Whenever $t|S_{i-1}^a|>1/2$, use factor one on that row for both signs. This decision is predictable, so the factors still have conditional mean one and lie in $[1/2,3/2]$. Keep the same transfer rule. The original scale is always available. Its paths lose at most $\log(1+\lfloor\log_2 B_*\rfloor)$ in the log mixture bound, absorbed in the existing remainder.

For any fixed pair and prefix of length $j'$ let $z_i=S_{i-1}^a d_i^e$ on the realized outcomes, $A=|\sum_{i\le j'}z_i|$, $D=\sum_{i\le j'}z_i^2$ and $M=\max_{i\le j'}|S_{i-1}^a|$. For $A>0$ set $t_*=\min(1/16,1/(2M),A/(2D))$. If $t_*\ge1/(16B_*)$, the largest grid point at most $t_*$ exceeds $t_*/2$ or equals $t_*$. It never skips on this prefix. The better sign gains at least $tA-t^2D\ge t_*A/4$. A path stopping at that prefix therefore gives this gain less the log prior and stopping costs, together $O_{m,d}(\log(2B_*))$. This comparison selects the scale in hindsight. The grid experiment uses floating point and is separate from the fixed-scale bit implementation.

\begin{center}
\small
\begin{tabular}{rrrr}
\toprule
$L$ & Grid & Polynomial base & Two regressions\\
\midrule
72 & 21.09 & $-58.91$ & $-59.60$\\
144 & 125.66 & $-83.15$ & $-83.81$\\
288 & 390.25 & $-117.03$ & $-96.25$\\
576 & 1317.82 & $-173.70$ & $-91.45$\\
1152 & 4763.42 & $-285.87$ & $-61.40$\\
\bottomrule
\end{tabular}
\end{center}
These are gains in nats over uniform on the same forward blocks. The grid uses the uniform base. The two-regression diagnostic starts both fits fresh, with degree five, radius three for the base and both update parameters set to $.125$. It uses the full nominal block and the permanent transfer in Section~8. The second fit improves the largest block by $224.47$ nats but the combined forecast still loses to uniform. The grid can also exploit repeated local patterns. Its gain alone cannot identify the contribution of signed area.

The direction of motion is far from the only source of predictability. A half-count predictor using the last two symbols earned 580,890 nats on the largest forward block, exploiting repetitive tours. A degree-five clipped polynomial base with $\gamma=.125$, $R=3$ lost 285.87 nats there. With $\gamma=.001$ it earned 53,145. Neither setting is presented as a theorem calibration. The ability of a sequential fit to change within a block is material. Theorem~\ref{th:area} concerns deterministic curves, including those selected in hindsight from a uniformly smooth family.

\smallhead{Removing advance knowledge of the direction.}
In a follow-up, for each ordered symbol pair $(a,j)$ we added $\lambda T_{i-1}^a/b$ to just logit $j$ of the uniform base and renormalized. We mixed these experts and the unchanged base with equal priors, using both signs of $1,4,16,64$ without stopping. On the largest ternary block the mixture earned 513.79 and 499.59 nats in the two orientations and 1.99 and 6.38 on the controls. With four relabeled symbols and 32-edge tours the corresponding gains were 294.28, 279.64, 6.71 and 8.41. An online frequency logistic fit with inverse ridge 100 earned 6,984 nats on the largest forward ternary case. Thus the directed signal can be found without its orientation, while simpler features can carry much more information. The protocol was set after the first comparison. This variant has no claimed worst-case guarantee on general words.

\smallhead{Two fitted regressions.}
For Section~\ref{sec:flow} a separate floating-point implementation uses log posterior weights, allowing a temporarily negligible alternative to recover. In checks covering 344 short paths and 1,583 rows, including clipped updates in both regressions, the largest error against direct solves and explicit mixtures over all cuts was $3.2\cdot10^{-14}$. A 16,384-row test verified recovery after the log weight fell below $-1{,}378$.

We also scored 24 streams, each of length 32,768, with the two fits, $R=3$, both curvature settings .125, $\delta=1/4$ and the stated degree schedule. These are engineering settings. With three states and labels, the label source used logits $4\tanh(\Omega q)+1.5\,\mathbf e_{(s+1)\bmod 3}$ for full empirical state frequencies $q$ and current state $s$. We separately chose at each step the combined predictor's least likely label. Table~\ref{tab:order} averages three seeds. The controlled source copies the previous label into the new state with probability .75, otherwise drawing a uniform state.

\begin{table}[ht]
\centering\small
\caption{Cost $\sum J_P(H)^2/P$ for a specified table, and cumulative losses of the combined predictor minus a comparison method in nats. Positive means worse. Reader is the fixed generating rule. The last column uses opposed labels.}\label{tab:order}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
 & \multicolumn{4}{c}{Reader-generated labels} & Opposed\\
\cmidrule(lr){2-5}
Input order & Cost & vs.\ reader & vs.\ base & vs.\ counts & vs.\ base\\
\midrule
Independent uniform & 5.85 & 688.7 & 15.8 & 637.2 & 22.4\\
Permutations & .54 & 688.0 & 15.6 & 660.8 & 22.0\\
Sorted runs & 2956.73 & 443.0 & $-344.2$ & $-1273.1$ & 23.0\\
Controlled & 2.97 & 688.7 & 16.6 & 650.6 & 22.5\\
\bottomrule
\end{tabular}
\end{table}

The uniform table gives a very different charge before and after sorting a concatenation of random three-symbol permutations into three runs, although the global histogram is unchanged. For the controlled case we use the known kernel for scoring the charge only. These charges are upper estimates of the infimum, with no fitted scale factor. The charge is a worst-case proof term and did not rank the realized excess losses. The second regression helped most on sorted runs with generated labels and lost against the base in the other listed regimes. The half-count predictor by current state was strong on the other generated regimes. Across all paths, the combined cost relative to the base obeyed its separate $\log 2$ bound per block.

\smallhead{A separate practical question.}
See Appendix~\ref{sec:transfer} for the separate time-feature experiment.

\section{Where the result sits}
Universal coding of individual sequences \cite{sh}, sequential prediction with side information \cite{bhatt,liu} and entropy bounds for log loss \cite{jia} provide the information-theoretic setting. Work on autoregressive transformer dynamics \cite{blumer} gives a close precedent for using a stationary distribution at frozen history. The earlier word manuscript \cite{word} already gives the sharp order, a smooth trajectory argument and a discrepancy method for the information problem. The two-layer companion \cite{prev} uses online Newton on a different feature class with separate inputs and labels. Here computing predictions at the single-word rate requires controlling fluctuations without computing a supremum over future words.

A particularly close comparison is online learning with a bounded number of conditional covariate laws \cite{wu}. There is overlap for exogenous Markov contexts and in the logarithmic powers reported for mixable loss. Their finite-VC comparison on the current covariate does not directly treat a reader of the full history. Replacing the covariate by that history can produce an increasing number of conditional laws even for independent symbols. Conversely, our result requires bounded analytic operations and a finite alphabet. In \eqref{eq:flow} the input condition can be verified pathwise, without a probability model.

The optimization and probability tools have direct precedents. Logistic recalibration of a reference forecast also has earlier guarantees \cite{feng}. Other ingredients include logarithmic regret and projection on the current constraint \cite{hazan,luo,agarwal}, products using previous average outcomes \cite{kumon}, mixtures of stopped wealth processes \cite{dawid} and ordered iterated sums in pathwise integration and trading \cite{pp,sig}. Our claim concerns the reduction for this class of readers. Uniform control of network histories, the finite-state Poisson equation, replacement by the learner's own predictions, and the retained curvature together make two orders of observable errors sufficient.

Large alphabets, unbounded score concentration, position dependence outside the finite state and normalization without a uniform regularity margin remain issues. Even with a small alphabet the worst-case constants can be large. For separate streams with many departures from every finite feedback law, the discrepancy term can be vacuous. Determining a sharp interpolation and finding an economical implementation with useful constants are open problems.
\appendix
\section{Time features in sequential count predictors}\label{sec:transfer}
Do explicit time trends help strong sequential count predictors? We used causal fixed-share mixtures of count and context-tree predictors, optionally adding logistic intercepts and empirical frequencies, then adding degree-one and degree-four time features within dyadic epochs or half epochs. This study uses an approximate Fisher update and no pair correction. It tests the time component in a different algorithm. Each source starts afresh. The full protocol, generator laws, per-document tables, code and the later diagnostic ablation are in the supplement.

\begin{table}[ht]
\centering\small
\caption{Bits per symbol. Lower is better. Counts uses only count and tree methods. Base extends it without explicit time polynomials. Plus adds those features. Synthetic rows average six streams of 131,072 predictions each.}\label{tab:transfer}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Source & Counts & Base & Plus & Base minus Plus\\
\midrule
Uniform-head generator & 1.013327 & 1.008945 & 1.008949 & $-.000005$\\
Exogenous log-time wave & 1.025654 & 1.025655 & 1.020734 & $.004921$\\
Abrupt changes & .855380 & .855000 & .854510 & $.000490$\\
Order-four source & .800075 & .800073 & .800076 & $-.000004$\\
Five documents, pooled & .893076 & .892872 & .892750 & $.000123$\\
\bottomrule
\end{tabular}
\end{table}

Across 18 previously used mathematical manuscripts each character was mapped to one of eight typographic classes. The five designated test documents together supplied 3,643,601 predictions. They belong to one series and are descriptive units. Gains were positive on five of five, but the equal-document mean of .000197 and pooled mean of .000123 bits both missed the predeclared .001 threshold. In this CPU implementation the measured cost rose from 5.40 to 9.91 microseconds per prediction. A post hoc matched-prior ablation traced almost all the small improvement in that ablation to a time correction of a switching context tree. The directly fitted curves helped most on the externally imposed wave. On the uniform-head generator even a shared empirical-frequency logistic fit scored 1.008818, better than the full mixture. These tests provide no evidence of an improvement in language modeling at scale.

\section{Reference trajectories for a finite state space}\label{app:struct}
We prove Lemma~\ref{lem:analytic}, adapting the analytic and bounded-variation arguments of \cite{word} to a finite rule. There is no quantization of the reference function in this proof.

\smallhead{Stationary map.}
All real hidden states have sup norm at most $M_0+T$. Thus all probabilities have a common positive lower bound $\lambda$. The stochastic matrices $K_g$ with the prescribed edge rule and $g_{sy}\ge\lambda$ form a compact family. With $\rho$ uniform on the states,
\[
 \pi_g=\rho(I-K_g+\mathbf1\rho)^{-1}.
\]
Indeed premultiplying a putative null vector equation by the unique stationary row first gives $\rho v=0$ and then $K_g v=v$. A harmonic vector is constant on the unique closed class and consequently constant everywhere by absorption from transient states. This proves invertibility. The inverse is uniformly analytic in a neighborhood of the compact set. The same conclusion holds with $\rho$ replaced by $\pi_g$ in the inverse used for the Poisson equation. These arguments need no lower bound on every entry of $K_g$.

\smallhead{Deterministic integral equations.}
Supply a candidate density $\nu(t)$ on the $d$ states. Begin with $Z_s(t)=e_s$ for each hypothetical query state. At a layer write
\[
 G(z,v)=\exp(z^\T Qv)(1,Dv),\qquad
 O(z)=P^{-1}\sum_{u=1}^P G(z,z_u),
\]
where the old source states are the actual ones at the input of this layer. Compute
\[
 \mathcal J_\nu(z,t)=O(z)+\int_0^t\sum_c\nu_c(w)G(z,Z_c(w))\,\ud w.
\]
At $z=Z_s(t)$ divide the vector coordinates by the first and use this head in \eqref{eq:layer}. All new states are computed simultaneously from the preceding layer. Write $g_\nu(t)$ for the final table. We seek $\nu(t)=\pi_{g_\nu(t)}$.

At zero the output is independent of $\nu$. On $|t|\le r$ use the closed sup ball of radius one about the constant $\pi_{g_\nu(0)}$, on continuous functions holomorphic in the interior. Integrate on the segment from zero. The absolute parameter bounds control $G$ and its first two derivatives in the sup operator norms, uniformly in dimension, on a fixed complex neighborhood of the real state box. The old denominator has a uniform positive lower bound on the real box. Small query displacements and a new integral of size $O(r)$ keep division regular. The real preactivations lie in a fixed interval with a uniform neighborhood free of poles of $\tanh$. The output softmax also has bounded derivatives there after shrinking neighborhoods.

More explicitly, the largest deviation $d_j$ at layer $j$ from the states at zero obeys
\[
 d_{j+1}\le(1+C h_j)d_j+C h_j r,\qquad d_0=0
\]
while the states remain in these neighborhoods. Iteration gives $d_j\le C_T r$, closing the induction for small enough $r$. For two densities the state difference obeys the same recurrence with the additive term replaced by $C h_j r\nm{\nu-\widetilde\nu}_\infty$, since old sources are identical and the new source perturbations also enter under the integral. Thus the stationary map composed with this construction is a self-map and a contraction after reducing $r$. Its fixed point is real on the real axis by conjugation symmetry. For nonnegative real times the table is positive and the stationary row is a probability row. The relative logits are just differences of readout scores, analytic with bounded norm. Cauchy's estimate gives bounded first time derivatives on the half disk at all layers.

\smallhead{Variation along a path.}
Fix that solution $g,\nu$. Use the actual hypothetical queries $Z_{i,s}^{\rm act}$ from Section~\ref{sec:structure}. At any layer the actual head pair before division at a free query is
\[
 \mathcal J_i(z)=O(z)+P^{-1}\sum_{v\le i}G(z,Z_{v,s_v}^{\rm act}).
\]
On a real bounded query box its increments in $C^1$ norm are $O(1/P)$, and its first two derivatives are uniformly bounded. The deterministic pair has the same bounds. The largest adjacent increment of the actual hypothetical queries for fixed $s$ therefore obeys
\[
 u_{j+1}\le(1+C h_j)u_j+C h_j/P,\qquad u_0=0 .
\]
Both query sequences have increments $O_T(1/P)$ and uniformly bounded variation. In particular each mean-value derivative on the segment between the two arguments of a smooth row operation has bounded variation, using the bounded second derivative. Interpolate head pairs before division, keeping the denominator positive.

\smallhead{Induction.}
Prove \eqref{eq:struct} first for the vector differences $Z_{i,s}^{\rm act}-Z_s(t_i)$ at every layer, with variation bounds $K_j$ on coefficients and $K_j(1+D_*)/P$ on remainders. At the initial layer $K_0=0$. In particular the sup error is $O_d(K_j(1+D_*)/P)$.

At a common free query replace the local source states of $\mathcal J_i$ by $Z_{s_v}(t_v)$. The difference forms partial sums of $C^1$ functions with total variation norm bounded by $C(b/P)K_j(1+D_*)/P$, by the mixed derivative bound. Put $G_{c,v}(z)=G(z,Z_c(t_v))$. The remaining difference with $\mathcal J_\nu(z,t_i)$ is
\[
 \frac1P\sum_c G_{c,i}(z)E_{ic}
 -\frac1P\sum_c\sum_{v<i}(G_{c,v+1}(z)-G_{c,v}(z))E_{vc}
 +\mathcal E_i(z).
\]
This follows by summation by parts using the cell integrals of $\nu_c$. The accumulated right-endpoint quadrature error $\mathcal E$ has BV norm in $C^1$ at most $Cb/P^2$ by the derivative bound on $Z$. The second term has BV norm at most $CbD_*/P^2$ in $C^1$. The coefficients of the first term have bounded variation in $C^1$. Evaluating at $Z_s(t_i)$ preserves these bounds up to constants by the variation of the query.

Changing the query of $\mathcal J_i$ itself acts on the prior state difference by a bounded-variation linear operator. Integrate its derivative on the connecting segment and use the $C^1$ increments and bounded second derivatives above. The same argument applies to the update before the residual step using the joint differences of pairs and states. Products preserve both types of terms. Consequently
\[
 K_{j+1}\le (1+C h_j)K_j+C h_j .
\]
Iteration and a single smooth readout give Lemma~\ref{lem:analytic}. This induction treats every realized input list, regardless of its relation to the labels. Feedback enters the comparison in Lemma~\ref{lem:visits}.

\end{document}